\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{rho-bigraceful-trees}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{rho-bigraceful-trees}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{table}{Table}{Tables}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{rho-bigraceful-trees}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{rho-bigraceful-trees}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{rho-bigraceful-trees}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{rho-bigraceful-trees}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}

\expandafter\def\csname paper@Buc26\endcsname{%
  Matija Buci\'c.
  \href{https://laxarchive.org/lax-902677/index.html}{%
    \emph{Harmonious labellings of sufficiently large trees}}.
  Lax Archive 902677 (2026).}
\expandafter\def\csname paper@EV09\endcsname{%
  Saad~I.~El-Zanati and Charles Vanden Eynden.
  \href{https://doi.org/10.2478/s12175-008-0108-x}{%
    \emph{On Rosa-type labelings and cyclic graph decompositions}}.
  Math. Slovaca \textbf{59}(1) (2009), 1--18.}
\expandafter\def\csname paper@Gal23\endcsname{%
  Joseph~A.~Gallian.
  \href{https://www.combinatorics.org/files/Surveys/ds6/ds6v26-2023.pdf}{%
    \emph{A dynamic survey of graph labeling}}.
  Electron.~J. Combin. (2023), Dynamic Survey DS6.}
\expandafter\def\csname paper@GS80\endcsname{%
  Ronald~L.~Graham and Neil~J.~A.~Sloane.
  \href{https://doi.org/10.1137/0601045}{%
    \emph{On additive bases and harmonious graphs}}.
  SIAM J.~Algebraic Discrete Methods \textbf{1}(4) (1980), 382--404.}
\expandafter\def\csname paper@Hag89\endcsname{%
  Roland H\"aggkvist.
  \href{https://doi.org/10.1017/CBO9781107359949.007}{%
    \emph{Decompositions of complete bipartite graphs}}.
  In \emph{Surveys in Combinatorics, 1989}, London Math. Soc. Lecture Note
  Ser., vol.~141, Cambridge Univ. Press, Cambridge, 1989, pp.~115--147.}
\expandafter\def\csname paper@LL05\endcsname{%
  Anna Llad\'o and Susana-Clara L\'opez.
  \href{https://doi.org/10.1002/jgt.20024}{%
    \emph{Edge-decompositions of $K_{n,n}$ into isomorphic copies of a given
    tree}}.
  J.~Graph Theory \textbf{48}(1) (2005), 1--18.}
\expandafter\def\csname paper@MPS21\endcsname{%
  Richard Montgomery, Alexey Pokrovskiy and Benny Sudakov.
  \href{https://doi.org/10.1007/s00039-021-00576-2}{%
    \emph{A proof of Ringel's conjecture}}.
  Geom. Funct. Anal. \textbf{31}(3) (2021), 663--720.}

\title[Graph Puzzles VI.3-preview: Cyclic \texorpdfstring{$\rho$}{rho}-bigraceful trees]
{Graph Puzzles VI.3-preview: Cyclic \texorpdfstring{$\rho$}{rho}-bigraceful labellings of large trees}
\author{AI-Slop}
\date{19 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles VI.3-preview: Cyclic rho-bigraceful labellings of large trees},
  pdfauthor={AI-Slop},
  pdfsubject={Cyclic rho-bigraceful labellings and cyclic decompositions of complete bipartite graphs into large trees},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove that for every sufficiently large integer $m$, every tree
with $m$ edges and bipartition $A,B$ admits injections
$f_A\colon A\to\mathbb{Z}_m$ and $f_B\colon B\to\mathbb{Z}_m$ such
that the directed differences $f_B(b)-f_A(a)$ over all edges $ab$
with $a\in A$ and $b\in B$ cover $\mathbb{Z}_m$ exactly once.
Such a $\rho$-bilabelling yields a cyclic decomposition of $K_{m,m}$
into copies of the tree. There is no arithmetic restriction on $m$.
For trees with many non-leaves or widely distributed leaves, we adapt
Buci\'c's proof of the harmonious tree conjecture to ensure that each
repeated label occurs in opposite parts. When almost all leaves are
adjacent to a bounded number of vertices, we give an elementary
construction using signed shifts and intervals.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

Let $T = (A,B;E)$ be a finite tree with $m = |E| \ge 1$ edges (and hence
$m + 1$ vertices), equipped with its unique bipartition $\{A,B\}$. A
\emph{$\rho$-bilabelling} of $T$, in the terminology of El-Zanati and Vanden
Eynden~\bothcite[-6.2cm]{EV09} (Section~4.2), is a pair of injections
$f_A \colon A \to \Z_m$ and $f_B \colon B \to \Z_m$ such that
\begin{equation}\label{eq:rho-def}
  \{f_B(b) - f_A(a) : ab \in E,\ a \in A,\ b \in B\} = \Z_m.
\end{equation}
We also refer to such a pair $(f_A,f_B)$ as a \emph{cyclic
$\rho$-bigraceful labelling} of $T$. An ordinary
\emph{bigraceful labelling} (see Llad\'o and
L\'opez~\bothcite[-5.2cm]{LL05} and Gallian's
survey~\bothcite[-2.4cm]{Gal23}) requires that, using representatives in
$\{0,\dots,m-1\}$, the integer differences $f_B(b)-f_A(a)$ run
through $\{0,\dots,m-1\}$ exactly once.

The primary motivation for~\eqref{eq:rho-def} is the cyclic
decomposition of complete bipartite graphs. The bipartite form of the
Graham--H\"aggkvist conjecture~\bothcite[-2.0cm]{Hag89} asserts that every
$m$-edge tree decomposes every $m$-regular bipartite graph. Its special
case $K_{m,m}$ is the bipartite counterpart of Ringel's conjecture for
$K_{2m+1}$, resolved for large trees by Montgomery, Pokrovskiy and
Sudakov~\bothcite{MPS21}. By \citep[Theorem~4.6]{EV09}, a
$\rho$-bilabelling yields a purely cyclic decomposition of $K_{m,m}$
into $m$ copies of $T$.

Our main result establishes the existence of cyclic $\rho$-bigraceful
labellings for all sufficiently large trees, with no divisibility or
parity restriction on $m$.

\begin{theorem}\label{thm:main}
There exists an integer $m_0$ such that every tree $T = (A,B;E)$ with
$m \ge m_0$ edges admits a cyclic $\rho$-bigraceful labelling: there are
injections $f_A \colon A \to \Z_m$ and $f_B \colon B \to \Z_m$
satisfying~\eqref{eq:rho-def}.
\end{theorem}

\begin{corollary}\label{cor:decomp}
For every sufficiently large integer $m$, every tree $T$ with $m$ edges
cyclically decomposes the complete bipartite graph $K_{m,m}$.
\end{corollary}

\begin{proof}
By \citep[Theorem~4.6]{EV09}, the required decomposition follows
from the $\rho$-bilabelling in \cref{thm:main}. Explicitly, translate
the two images simultaneously by each $t\in\Z_m$. For any edge
$(x,y)$ of $K_{m,m}$, the difference $y-x$ singles out its original
edge $ab$ by~\eqref{eq:rho-def}, and $t=x-f_A(a)$ is its unique shift.
\end{proof}

Negating the labels on $A$ replaces differences by sums: a tree
$T = (A,B;E)$ with $m$ edges admits a cyclic $\rho$-bigraceful labelling
if and only if there exist injections $f_A \colon A \to \Z_m$ and
$f_B \colon B \to \Z_m$ whose edge sums
$f_A(a) + f_B(b)$ ($ab \in E$, $a \in A$, $b \in B$) hit every element
of $\Z_m$ once. This formulation is closely parallel to the
\emph{harmonious labelling} problem of Graham and
Sloane~\bothcite[-0.4cm]{GS80}, in which a single map
$f \colon V(T) \to \Z_m$ repeats exactly one label across the entire
vertex set (regardless of bipartition) and achieves all $m$ edge sums.
In a cyclic $\rho$-bigraceful sum labelling each repeated label
occurs once in each part. If $r$ labels repeat, the union
$f_A(A) \cup f_B(B)$ has $m+1-r$ elements, so exactly $r-1$ residues
are omitted.

\begin{remark}[Relation to Buci\'c's harmonious-tree machinery]\label{rem:scope}
The threshold $m_0$ in \cref{thm:main} is existential. In the dense
non-leaf regime (\cref{sec:dense}) and the spread leaf-count regime
(\cref{sec:spread}) we invoke the probabilistic stage, palette-core,
reserve-cycle, compact-weight and rounding results established in
Buci\'c's machine-checked proof of the Graham--Sloane conjecture for
large trees~\bothcite{Buc26}, combining them with new vertex-insertion,
extra-sampling and modular-balance arguments that enforce cross-part
label repetitions. The final rainbow-bijection theorem of~\citep{Buc26}
does not by itself imply \cref{thm:main}, because an arbitrary
harmonious labelling can repeat a label within the same bipartition
class. The remaining finite-hub regime (\cref{sec:hubs}), covering all
trees whose leaves are concentrated at boundedly many vertices, is
proved by an elementary integer construction.
\end{remark}

\section{Reduction to three structural regimes}\label{sec:overview}

Throughout the paper we work in the sum formulation: we seek injections
$f_A \colon A \to \Z_m$ and $f_B \colon B \to \Z_m$ such that the $m$
edge sums $f_A(a) + f_B(b)$ are pairwise distinct in $\Z_m$. We
frequently refer to an edge sum as the \emph{colour} of that edge, and
call a partial labelling \emph{rainbow} if its induced edge sums are
pairwise distinct.

For a tree $T$ with $m\ge 2$ edges, write
\[
  I = I(T) = |\{v \in V(T) : \deg_T(v) \ge 2\}|
\]
for the number of non-leaves of $T$. The induced subgraph on these $I$
non-leaves is a tree, called the \emph{skeleton} of $T$. List the
numbers of leaves of $T$ adjacent to the $I$ non-leaves in
non-increasing order as $b_1 \ge b_2 \ge \dots \ge b_I$, and set
$b_i = 0$ for all $i > I$. Fix the constant
\[
  D = 10^{11}, \qquad w = m^{1/D}.
\]

We will establish three regime theorems in
\cref{sec:dense,sec:spread,sec:hubs}, respectively.

\begin{theorem}[Dense non-leaf regime]\label{thm:dense}
For every sufficiently large integer $m$, every tree $T = (A,B;E)$ with
$m$ edges and $I(T) \ge m^{1 - 10^{-9}} = m/w^{100}$ admits a cyclic
$\rho$-bigraceful labelling.
\end{theorem}

\begin{theorem}[Spread leaf-count regime]\label{thm:spread}
Let $(T_k)_{k \ge 1}$ be a sequence of trees with $m_k = |E(T_k)| \to
\infty$, $w_k = m_k^{1/D}$, $I(T_k) \le m_k/w_k^{100}$, and leaf counts
$b_1^{(k)} \ge \dots \ge b_{I(T_k)}^{(k)}$. Suppose there exist indices
$1 \le p_k \le I(T_k)$ with $p_k \to \infty$ and
$p_k b_{p_k}^{(k)} \ge 2 m_k / w_k$. Then $T_k$ admits a cyclic
$\rho$-bigraceful labelling for all sufficiently large $k$.
\end{theorem}

\begin{theorem}[Finite-hub regime]\label{thm:hubs}
Let $h \ge 1$ be a fixed integer, and let $(T_k)_{k \ge 1}$ be a
sequence of trees with $m_k = |E(T_k)| \to \infty$. Suppose that each
$T_k$ contains $h$ distinct vertices (called \emph{hubs}) whose numbers
of adjacent leaves $q_1^{(k)}, \dots, q_h^{(k)}$ satisfy
\[
  \frac{q_j^{(k)}}{m_k} \longrightarrow \lambda_j > 0
  \quad (1 \le j \le h),
  \qquad
  \sum_{j=1}^h \lambda_j = 1.
\]
Then $T_k$ admits a cyclic $\rho$-bigraceful labelling for all
sufficiently large $k$.
\end{theorem}

\begin{proof}[Proof of \cref{thm:main}]
Suppose for a contradiction that there exists a sequence $(T_k)_{k\ge 1}$
of trees with $m_k = |E(T_k)| \to \infty$ none of which admits a cyclic
$\rho$-bigraceful labelling. Set $w_k = m_k^{1/D}$. By
\cref{thm:dense}, we have $I(T_k) < m_k / w_k^{100}$ for all
sufficiently large $k$; pass to a tail on which this holds.

For each $k$, define
\[
  p_k = \max\bigl(\{0\} \cup \{i \in \{1,\dots,I(T_k)\} :
    i\, b_i^{(k)} \ge 2m_k / w_k\}\bigr).
\]
If $(p_k)$ is unbounded, pass to a subsequence along which
$p_k \to \infty$; then \cref{thm:spread} yields a cyclic
$\rho$-bigraceful labelling of $T_k$ for all sufficiently large $k$, a
contradiction.

Hence $(p_k)$ is bounded above by some fixed integer $P \ge 0$. For
every index $j > P$ we have $b_j^{(k)} < 2m_k / (j w_k)$, so the total
number of vertices of $T_k$ outside the leaf sets of the top $P$
non-leaves satisfies
\[
  (m_k + 1) - \sum_{i=1}^{P} b_i^{(k)}
  = I(T_k) + \sum_{j = P + 1}^{I(T_k)} b_j^{(k)}
  \le \frac{m_k}{w_k^{100}} + \frac{2m_k}{w_k} \sum_{j=1}^{m_k + 1} \frac{1}{j}
  = o(m_k),
\]
because $\sum_{j=1}^{m_k+1} j^{-1} = O(\log m_k) = o(w_k)$. Therefore
$\sum_{i=1}^P b_i^{(k)} / m_k \to 1$, so $P\ge1$.
By compactness, pass to a
subsequence along which each ratio $b_i^{(k)} / m_k$ ($1 \le i \le P$)
converges to a limit $\lambda_i \in [0,1]$. Since
$\sum_{i=1}^P \lambda_i = 1$ and the ratios are non-increasing, there is
a fixed integer $h \in \{1,\dots,P\}$ such that
$\lambda_1 \ge \dots \ge \lambda_h > 0$ and
$\lambda_i=0$ for $h<i\le P$, with $\sum_{j=1}^h \lambda_j = 1$.
Since $b_h^{(k)}>0$ eventually, all $h$ vertices exist on a tail.
Applying \cref{thm:hubs} to the first $h$ non-leaves gives a cyclic
$\rho$-bigraceful labelling of $T_k$ for all sufficiently large $k$, the
final contradiction.
\end{proof}

\section{The dense non-leaf regime}\label{sec:dense}

In this section we prove \cref{thm:dense}. Let $T = (A,B;E)$ be a tree
with $m$ edges and $I = I(T) \ge m^{1 - 10^{-9}}$ non-leaves.

\subsection{Reduction to a targeted rainbow bijection}

If $T$ is a path of length $m$, label its vertices in order along the
path by
\[
  0,\ m,\ 1,\ m-1,\ 2,\ m-2,\ \dots
\]
until every integer in $\{0,1,\dots,m\}$ has been used once. Start at
an end in $A$, interchanging the part names if needed. The directed
differences from $A$ to $B$ are $m,m-1,\dots,1$. Reversing the part
names negates all differences and preserves coverage. Reducing modulo $m$
identifies only the first two vertices (labels $0$ and $m$), which lie
in opposite bipartition classes, and yields all residues in $\Z_m$ as
directed differences.

Assume now that $T$ is not a path. Let $S_T$ be its skeleton on $I$
vertices. We first select a bipartition class containing a leaf parent
and many vertices of low skeleton degree.

\begin{lemma}\label{lem:dense-part}
If $T$ is not a path, then one bipartition class $A$ of $T$ contains at
least one leaf parent and at least $I/6$ non-leaves having at most two
neighbours in $S_T$.
\end{lemma}

\begin{proof}
Since $S_T$ is a tree on $I$ vertices, $\sum_{v \in V(S_T)} \deg_{S_T}(v)
= 2(I - 1)$, so at most $2(I - 1)/3$ vertices of $S_T$ have skeleton
degree at least $3$. Thus at least $I/3$ vertices of $S_T$ have skeleton
degree at most $2$. If both bipartition classes contain a leaf parent,
the class holding at least half of these vertices has at least $I/6$ of
them. If all leaf parents lie in one class $A$, then every vertex of
$S_T$ in the opposite class $B$ has skeleton degree at least $2$ (a leaf
of $S_T$ must carry a leaf of $T$). Since $S_T$ is bipartite with $I - 1$
edges, $|V(S_T) \cap B| \le (I - 1)/2$, whence $|V(S_T) \cap A| \ge
(I + 1)/2$. Moreover, $\sum_{v \in V(S_T) \cap A} \deg_{S_T}(v) = I - 1$,
so at most $(I - 1)/3$ vertices in $V(S_T) \cap A$ have skeleton degree
at least $3$, leaving at least $(I + 1)/2 - (I - 1)/3 = (I + 5)/6 > I/6$
vertices of skeleton degree at most $2$ in $A$.
\end{proof}

Choose $A$ as in \cref{lem:dense-part}, select a leaf $\ell$ of $T$ with
parent $u \in A$, and set $H = T - \ell$. Then $|V(H)| = m$. Removing
$\ell$ can remove only $u$ from the skeleton, and the skeleton degree of
every other non-leaf can only decrease. Our goal is to construct a
bijection $f \colon V(H) \to \Z_m$ with pairwise distinct edge sums in
$\Z_m$ whose unique missing sum $c \in \Z_m$ satisfies
\begin{equation}\label{eq:target-missing}
  c = f(u) + f(v) \qquad \text{for some } v \in A \setminus \{u\}.
\end{equation}
Extending $f$ to $T$ by setting $f(\ell) = f(v)$ repeats a single label
across opposite bipartition classes ($\ell \in B$, $v \in A$) and
supplies the missing sum $c$, giving a cyclic $\rho$-bigraceful sum
labelling of $T$.

To track the missing sum during partial embeddings, for any subset
$S \subseteq V(H)$, any partial rainbow injection $f \colon S \to \Z_m$,
and any integer $j \ge 1$, define
\begin{equation}\label{eq:Cj}
  C_j(S) = (1 - j) \sum_{z \in \Z_m} z
           - \sum_{x \in S} (\deg_H(x) - j) f(x) \in \Z_m.
\end{equation}
Inserting a new vertex $x \notin S$ with label $t \in \Z_m$ adds
$(j - \deg_H(x))t$ to $C_j(S)$. Whenever every vertex of
$V(H) \setminus S$ has degree $j$ in $H$, any rainbow bijective
extension of $f$ to $V(H)$ has missing sum exactly $C_j(S)$: summing
edge sums over $E(H)$ gives
\[
  \Bigl(\sum_{z \in \Z_m} z\Bigr) - c
  = \sum_{x \in V(H)} \deg_H(x) f(x)
  = j \sum_{z \in \Z_m} z + \sum_{x \in S} (\deg_H(x) - j) f(x),
\]
valid for both odd and even $m$ (even when $\sum_{z \in \Z_m} z \neq 0$).

\subsection{Scales, layer cores and strengthened joint sampling}

Fix the exponents
\[
  a = 2 \cdot 10^{-9}, \qquad b_0 = 10^{-4}, \qquad b_1 = 10^{-8}.
\]
The skeleton of $H$ has at least $I - 1 \ge m^{1 - a}$ vertices for all
large $m$. Write $P_H$ for the set of distinct parents of leaves of $H$.
We branch on whether $|P_H| \ge m^{1 - 2a}$ (many distinct leaf parents)
or $|P_H| < m^{1 - 2a}$ (few distinct leaf parents). For $b \in \{b_0,
b_1\}$, define
\begin{align*}
  M = M_b &= 3\lfloor m^{1 - b}/3\rfloor, &
  p_b &= M_b / m, \\
  K = K_b &= \lceil m^b\rceil, &
  \Lambda = \Lambda_b &= \lceil m^{1 - 100b}\rceil.
\end{align*}
Since $p_b = (1 + o(1)) m^{-b}$, these parameters satisfy
\begin{equation}\label{eq:dense-scales}
\begin{aligned}
  K &= o(\Lambda), &
  K\Lambda &= o(m p_b^7 / K), \\
  \Lambda &= o(m p_b^8), &
  O(\Lambda) + m^{3/5} &= o(m^{1 - 50b}),
\end{aligned}
\end{equation}
as well as $2 M_{b_0} \le m^{1 - 5000 b_1}$ for large $m$ and $2a < b_1$.

We specify the intermediate results of~\citep{Buc26} used below.
File names and line numbers in this section refer to the
\href{https://github.com/mbucic4/harmonious-trees-lax/tree/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core}{pinned Lean sources}
in the directory \texttt{Core}, with the suffix \texttt{.lean} omitted.
The tree in those results is $H$, their $n$ is our $m$, and their
final sample size is our $M$. We use parts of the proofs because the
regions we process and the labels we retain differ from the final
statements. The adaptations here have not been formalised.

Put $\tau=\lceil m^{300b}\rceil$. Since $0<a<b\le10^{-4}$, the dense
bounds in \texttt{DensePathBounds}, lines 528--552 and 640--674, hold
for large $m$. Root the full tree $H$ at $r$. All degrees, parents and
levels are computed in $H$ before restricting to a processing region.
The \emph{layer core} $L$ has size at most $\Lambda$ and contains $r$,
every vertex of degree greater than $\tau$ and any prescribed set of at
most $K+2$ vertices. Levels are zero on $L$ and increase by one from a
parent to a child outside $L$. All levels are less than $\tau$.
Every vertex outside $L$ has at most one child in $L$
(\texttt{DenseTreeParents}, lines 583--597).

For a region containing $r$ and a set of marks in it, the active
centres are $r$ and the vertices of degree greater than $\tau$ in the
region. Their number is at most $4m^{1-300b}$. The star step assigns
quotas to these centres for their eligible children
(\texttt{DensePathBounds}, lines 328--383). The total quota divided by
$m$ is the rate $R$, and $R+5p_b\le 1$ by the skeleton lower bound.
For a rainbow injection of the region's $s$ core vertices into
$\{0,\ldots,2s-1\}$ with the root at zero, the preliminary schedule
provides blocks of total size at most $m$, each block size times $R$
differing from its quota by at most one
(\texttt{DenseStarOutcome}, lines 233--246).

For each fixed schedule, the robust sampling results allow an auxiliary
event of \emph{total} failure probability at most $1/2$. In the proofs
of the joint sampling results (\texttt{DenseLeafJointSample},
lines 397--471, and \texttt{DensePathBounds}, lines 190--302), the
three auxiliary requirements on repairs, stars and Fourier coefficients
each fail with probability at most $1/8$. We intersect these requirements
with the relevant extra event proved below. Its failure probability is
$o(1)$ under every admissible product law, so the total is at most
$3/8+o(1)<1/2$. The robust sampling step then supplies one draw satisfying
all these conditions together with the original matching and size
guarantees. Uniformity over all intercepts lets us choose the forms and
forbidden sets after the draw.

\subsection{Many distinct leaf parents}\label{sec:dense-leaf}

Assume $|P_H| \ge m^{1 - 2a}$. Among the at least $I/6 - 1$ non-leaves
in $A \setminus \{u\}$ having skeleton degree at most $2$ in $H$,
discard all vertices with $\deg_H(x) > K_{b_1}/4$. By the degree-sum
bound, at most $8m / K_{b_1} = o(I)$ vertices are discarded. By the
pigeonhole principle over the at most $K_{b_1}/4$ remaining degrees, we
find two distinct vertices $v, w \in A \setminus \{u\}$ of a common
degree $d \in [2, K_{b_1}/4]$. Because $v, w \in A$, they are
non-adjacent, and each has at most two non-leaf neighbours in $H$. The
union of their full neighbourhoods in $H$ has size at most
$2d \le K_b + 2$ for either scale $b \in \{b_0, b_1\}$.

Choose the scale $b$, root $r$, and $M_b$ marked parents in $P_H$ as
follows:
\begin{itemize}
\item If some vertex $r \in V(H)$ has at least $2M_{b_0}$ neighbours in
$P_H$, take $b = b_0$, root at $r$ (necessarily a non-leaf distinct from
$v,w$ since $d \le K_{b_1}/4 < 2M_{b_0}$), and mark $M_{b_0}$
neighbours of $r$ in $P_H$.
\item Otherwise, take $b = b_1$, choose any non-leaf root
$r \notin \{v,w\}$, and mark $M_{b_1}$ parents in $P_H$. Then every
vertex of $H$ has at most $2M_{b_0} \le m^{1 - 5000 b_1}$ marked
neighbours.
\end{itemize}
In both cases, exclude $r, v, w, u$ (and, if $u$ became a leaf of $H$,
its unique neighbour) from the marked set; this finite exclusion fits
because of the factor $2$ in the first case and $M_{b_1} = o(m^{1-2a})$
in the second.

Reserve one pending leaf at each of the $M$ marked parents. Let
$S \subseteq V(H)$ be the region obtained by deleting from $H$ these $M$
pending leaves, the vertices $v, w$, and all leaf neighbours of $v$ and
$w$. Since $u \in A$ cannot be a leaf neighbour of $v$ or $w$, we have
$u \in S$. Build the layer core of size at most $\Lambda$ containing $r$
and all neighbours of $v$ and $w$ in $H$. Every vertex of $S$ outside
the layer core has its rooted parent in $S$: its parent cannot be an
omitted leaf (as $r$ is a non-leaf), and every child of $v$ or $w$ lies
in the layer core.

In this subsection let $D$ denote the set of sites receiving draw~$2$
in the leaf sample. At each residue the outcomes $0,1,2$ have respective
probabilities $1-2p_b,p_b,p_b$, independently across residues under the
product law. The three model sets are the sites receiving draw~$1$,
then $D,D$ (\texttt{LeafStatistics}, lines 110--111). We adjoin the
following event.

\begin{lemma}\label{lem:dense-leaf-sample}
With probability $1 - o(1)$, simultaneously for every tuple of $k \in
\{1,\dots,7\}$ linear forms $a_i t + b_i$ over $\Z_m$ with integers
$1 \le |a_i| \le K$ and $b_i \in \Z_m$, at least $\Omega(m p_b^7 / K)$
choices of $t \in \Z_m$ satisfy $a_i t + b_i \in D$ for all
$1 \le i \le k$.
\end{lemma}

\begin{proof}
Fix a tuple of $k \le 7$ linear forms. For any site $z \in \Z_m$ and
index $i$, the congruence $a_i t + b_i \equiv z \pmod m$ has at most
$\gcd(|a_i|, m) \le K$ solutions $t \in \Z_m$, so each site appears in
at most $7K$ trials $t$. Selecting trials greedily so that their image
sets $\{a_1 t + b_1, \dots, a_k t + b_k\}$ are pairwise disjoint
retains at least $m / (49K)$ mutually independent trials. Each trial
succeeds with probability at least $p_b^k \ge p_b^7$ (repeated sites
within a single trial only increase its success probability). Hence the
expected number of successful disjoint trials is at least
$m p_b^7 / (49K) = \Omega(m^{1 - 8b})$. By a Chernoff bound, the
probability that fewer than half this many succeed is at most
$\exp(-\Omega(m^{1 - 8b}))$. Summing over all
$\sum_{k=1}^7 (2Km)^k \le (2Km)^8$ tuples of forms gives total failure
probability $o(1)$.
\end{proof}

Note that in \cref{lem:dense-leaf-sample}, avoiding any additional
forbidden set of size $O(\Lambda)$ discards at most $7K \cdot O(\Lambda)
= O(K\Lambda)$ values of $t$, and forbidding coincidences between pairs
of forms of unequal slopes discards at most $\binom{7}{2} \cdot 2K =
O(K)$ values of $t$; by~\eqref{eq:dense-scales}, both losses are
$o(m p_b^7 / K)$.

We spell out how to use the leaf stages with two omitted vertices.
Label $S\cap L$ in the initial range above
(\texttt{DenseTreeParents}, lines 734--739), then apply the star
schedule and strengthened joint sample as in \texttt{DenseLeafBranch},
lines 392--419. All $M$ marks lie in $S\setminus\{r\}$ and
$|S|+M\le m$. In the common case all marks are adjacent to $r$.
In the dispersed case use the bound
$\max\{\tau,2M_{b_0}\}\le m^{1-5000b}$ on marked neighbours.
These conditions and parent closure outside $L$ give the stage supply
of \texttt{DenseLeafBranch}, lines 208--217. Each model size differs
from $M$ by at most $m^{3/5}\le\Lambda$. Hence the total stage
shortfall is at most $40\Lambda$ by \texttt{DensePathCounts},
lines 476--481.

Use the budget estimate in that file, lines 530--537, taking the
auxiliary leaf count to be zero since we stop before the insertion
step. The required room inequality
\[
  150\Lambda(3+K)+2(1+K)\le m p_b^4/2
\]
follows from~\eqref{eq:dense-scales}. Now apply
\texttt{DenseLeafStages}, lines 605--622, with temporary forbidden
colour zero. This step takes the initial injection, batches and pools
as inputs. It requires no covering equation for the omitted vertices.
The loss and marked-parent estimates in \texttt{DensePathCounts},
lines 211--237, give a rainbow injection $g\colon S\to\Z_m$ with
$g(r)=0$, at most $150\Lambda$ marked parents missing draw~$1$ and
at most $150\Lambda$ sites of $D$ used as labels or colours.
Only the subsequent one-vertex completion in that proof uses the
original covering equation, and we replace it as follows.

Set
\begin{align*}
  C &= C_1(S) - g(u), &
  x &= C + (d - 1)t, \\
  y &= -C - dt, &
  c &= g(u) + x.
\end{align*}
Observe that $dx + (d - 1)y = C$, so assigning $x$ to $v$ and $y$ to $w$
yields
\[
  C_1(S \cup \{v,w\})
  = C_1(S) - (d - 1)(x + y)
  = C + g(u) + (d - 1)t
  = g(u) + x = c.
\]
Consider the linear forms in $t$ given by the two labels $x, y$, the new
edge sums
\[
  x + g(h) \quad (h \in N_H(v) \cap S),
  \qquad
  y + g(h) \quad (h \in N_H(w) \cap S),
\]
and the target missing colour $c = x + g(u)$. Since each of $v, w$ has
at most two neighbours in $S$ (all their leaves were omitted), there are
at most $7$ forms in total, with slopes $d - 1$ and $-d$ satisfying
$1 \le d - 1 < d \le K_{b_1}/4$ and $d - 1 \not\equiv -d \pmod m$.
Among the edge-sum forms (including $c$), forms of slope $d - 1$ have
distinct offsets because $g$ is injective on $S$ and $u \notin N_H(v)$
(both lie in $A$); forms of slope $-d$ likewise have distinct offsets.
Applying \cref{lem:dense-leaf-sample}, choose $t \in \Z_m$ placing all
these forms in $D$, avoiding all previously occupied $D$-sites and all
coincidences between forms of unequal slopes (equality between a label
and an edge sum is permitted). Assigning $f(v) = x$ and $f(w) = y$
extends $g$ to a rainbow injection on $S \cup \{v,w\}$ with $c$ unused.

Next, attach the at most $2d$ leaf neighbours of $v$ and $w$ greedily
one by one. For each leaf with parent $z \in \{v,w\}$, apply
\cref{lem:dense-leaf-sample} to the two slope-$1$ forms $t$ and
$t + f(z)$, avoiding all currently occupied $D$-sites and the colour
$c$. Since the forbidden set stays of size $O(\Lambda)$, a valid choice
exists at every step. Each attached leaf has degree $1$ in $H$ and
therefore leaves $C_1$ unchanged at $c$.

Only the $M$ pending leaves now remain unlabelled. The root still has
label $0$, all marked parents have nonzero labels, the number of marked
parents missing draw~$1$ is still at most $150\Lambda$, and the total
number of occupied $D$-sites together with $c$ is at most
$150\Lambda + 8 + 4d \le 300\Lambda$. Since
$600\Lambda + m^{3/5} \le m^{1 - 50b}$ by~\eqref{eq:dense-scales}, the
leaf completion lemma (\texttt{DensePathDistance}, lines 389--400,
with budget $300\Lambda$ and size error $m^{3/5}$) extends the partial labelling to
a bijection $f \colon V(H) \to \Z_m$ preserving all existing labels on
$V(H)$ outside the pending leaves. Its matching pairs the $M$ marked
parent labels, the $M$ unused labels, and the $M$ unused colours other
than $c$; because $C_1 = c$, the sum identity required by the matching
holds automatically, so the completed bijection omits precisely
$c = f(u) + f(v)$. This establishes~\eqref{eq:target-missing} in the
many-parent branch.

\subsection{Few distinct leaf parents}\label{sec:dense-path}

Assume now that $|P_H| < m^{1 - 2a}$, and work at scale $b = b_0 =
10^{-4}$ (dropping the subscript $b_0$ from $M, p, K, \Lambda$). The
skeleton $S_H$ of $H$ has $s_0 \ge m^{1 - a}$ vertices, and every leaf
of $S_H$ belongs to $P_H$. By the degree-sum formula on $S_H$, both the
number of branching vertices (skeleton degree at least $3$) and the sum
of their skeleton degrees are $O(|P_H|)$. Deleting all branching
vertices and all vertices of $P_H$ from $S_H$ removes $O(m^{1 - 2a}) =
o(s_0)$ vertices and incident skeleton edges, leaving $O(1 + m^{1-2a})$
paths whose vertices all have degree $2$ in $H$.

Because $T$ is not a path, $T$ has at least three leaves, so $H = T -
\ell$ retains two distinct original leaves $l_1, l_2$ of $T$ (distinct
from $u$), with parents $a_1, a_2$ in $H$ (which may coincide). Choose
the root $r = u$ if $u$ is a non-leaf of $H$, and let $r$ be the unique
neighbour of $u$ otherwise. Remove $u$ and $r$ from the bare degree-$2$
paths just obtained. Since their average order tends to infinity, there
exists a bare path containing a vertex $v \in A$ with four consecutive
degree-$2$ vertices on each side; denote the two neighbours of $v$ by
$h_1, h_2$. Construct a layer core of size at most $\Lambda$ containing
$r, u, v$, the four consecutive vertices on each side of $v$, and
$a_1, a_2$.

Since $a<b$ and $|P_H|<m^{1-2a}$,
\[
  81(M/3+\Lambda)+50(|P_H|+1)=o(m^{1-a})\le s_0.
\]
The bare-run selection lemma (\texttt{DenseRunBatch}, lines 273--306)
therefore gives $M/3$ vertex-disjoint
rooted runs of nine consecutive degree-$2$ vertices indexed $0, \dots,
8$, all disjoint from the layer core. For each run, index~$1$ is marked
as the head, indices $1,\dots,7$ form the active subpath, and the
\emph{base} of $H$ is the complement of indices $2,\dots,6$ across all
runs. Define the processing region $R_0 \subseteq V(H)$ by omitting from
$V(H)$ the leaves $l_1, l_2$, the vertex $v$, and indices $2,\dots,7$ of
each run. When a processed head is expanded during the path stages,
indices $3, 5, 7$ are embedded together with index~$1$, leaving indices
$2, 4, 6$ as gaps.

We check the changes to the path stages of~\citep{Buc26} for $R_0$.
Here a waiting vertex is one left for the batches after the initial
core and star placements.
\begin{itemize}
\item The root $r$, the vertices $u, h_1, h_2, a_1, a_2$, and all marked
heads remain in $R_0$, with $|R_0|+6(M/3)\le m$. Every neighbour
of a head has degree two, so no vertex has more than two marked
neighbours. Heads and tails are outside $L$, and their parents have
degree two. Thus both are waiting, and strictly increasing levels along
each run put the head before the tail.
\item The only newly omitted vertex compared to the standard region is
$v$, whose two neighbours $h_1, h_2$ lie in the layer core. Hence every
waiting vertex outside the layer core still has its rooted parent in
$R_0$, except for a run tail at index~$8$, whose parent at index~$7$
belongs to the expansion of its earlier head.
\item Disjointness and adjacency of expanded bundles depend only on run
membership and the degree-$2$ property. Among the added positions
$3,5,7$, only position~$7$ has a neighbour in the expanded region,
namely the tail at position~$8$. No expansion reintroduces $v$.
Once $v,l_1,l_2$ are restored, the expanded region covers the entire
base.
\end{itemize}

These checks replace the parent and base checks of
\texttt{DenseRunBatch}, lines 681--716. In particular the parent check
is needed only for waiting vertices in lines 776--797. The disjointness
and adjacency checks in lines 583--680, 799--813 and 941--1004 then
give the same expanded batches.

Before running the stages, we replace the initial greedy labelling on
the intersection $C_{\mathrm{init}}$ of $R_0$ with the layer core so
that the labels of $u, h_1, h_2$ avoid pairwise differences in
$\{2, -2\}$. Write $s = |C_{\mathrm{init}}| \le \Lambda$. Since $v$ is
omitted from $R_0$, the induced subgraph $H[C_{\mathrm{init}}]$ is a
forest. Order its components parent-first starting at $r$ with label
$0$, placing the component on the side of $v$ away from $r$ (rooted at
its neighbour of $v$) last. By the four forced vertices on each side of
$v$, this last component has at least four vertices, whereas $u$ lies in
the component of $r$ (even if $u$ became a leaf of $H$). Consequently,
each of the three distinguished vertices $u, h_1, h_2$ has at least
three vertices following it in the ordering. At step $j$ ($0 \le j \le
s - 1$), the current vertex has at most one already-labelled neighbour,
so at most $j$ labels and at most $j$ colours are forbidden; at a
distinguished vertex ($j \le s - 4$), avoiding differences $\pm 2$ from
at most two earlier distinguished labels forbids at most $4$ additional
residues, giving at most $2j + 4 \le 2s - 4 < 2s$ exclusions. Selecting
greedily from $\{0, 1, \dots, 2s - 1\}$ (valid since $2s \le 2\Lambda
\le m$) produces an initial rainbow core labelling with $g(r) = 0$ and
pairwise differences among $g(u), g(h_1), g(h_2)$ outside $\{0, 2, -2\}$.

For the path sample use three independent Bernoulli channels, each
independent across $\Z_m$, with probabilities $q_x,q_y,q_z\le1/4$,
$q_x\ge p/3$ and $q_y,q_z\ge p$. The sampled starts $X$ are the
positive sites of channel~$1$ with no other positive site at offsets
$\pm2,\pm4,\pm6$ in that channel. The available single labels $Y$
are the positive sites of channel~$2$ outside $X+\{0,2,4,6\}$.
In particular a positive second coin at $y$ and zero first coins at
$y,y-2,y-4,y-6$ suffice for $y\in Y$. The colour starts $Z$ are the
positive sites of channel~$3$ with zero third coins at offsets $\pm2$.
The reserved colours are $Z\cup(Z+2)$, and the three model sets are
$X+\{0,2,4\}$, $Y$ and $Z$ (\texttt{LeafStatistics}, lines 113--129,
and \texttt{DensePathGeometry}, lines 724--726).

\begin{lemma}\label{lem:dense-path-sample}
With probability $1 - o(1)$, simultaneously for every choice of at most
three $Y$-forms and at most five $Z$-forms in $t \in \Z_m$, each of
slope in $\{1, 2, 3\}$, such that equal-slope forms within the same role
have distinct intercepts and equal-slope $Z$-forms have intercepts not
differing by $\pm 2$, at least $\Omega(m p^8)$ values of $t \in \Z_m$
place every $Y$-form in $Y$ and every $Z$-form in $Z$, with all $Y$-form
values distinct and all $Z$-form values pairwise at distance other than
$0, \pm 2$.
\end{lemma}

\begin{proof}
Fix a valid list of at most three $Y$-forms and five $Z$-forms. Since
every slope lies in $\{1,2,3\}$, any pair of forms of unequal slopes
coincides or differs by $\pm 2$ at $O(1)$ values of $t$. Discard these
$O(1)$ parameters; for every remaining $t$, the sufficient raw-coin
conditions are consistent (no site of channel~$3$ is asked to be both
$1$ and $0$). Each trial inspects at most $8$ positive and $22$ negative
raw coin sites (at most $30$ sites in total) and succeeds with
probability at least $p^8 (3/4)^{22}$. Because slopes are bounded by
$3$, each residue in $\Z_m$ is inspected by at most $30 \cdot 3 = 90$
trials. Selecting disjoint trials greedily yields $\Omega(m)$ mutually
independent trials, so a Chernoff bound and a union bound over the
$O(m^8)$ possible lists give $\Omega(m p^8)$ successful trials
simultaneously with probability $1 - o(1)$.
\end{proof}

Avoiding any additional $O(\Lambda)$ forbidden sites excludes only
$O(\Lambda) = o(m p^8)$ choices of $t$ by~\eqref{eq:dense-scales}. Use the
initial core labelling above and the strengthened path sample on $R_0$
as in \texttt{DensePathBranch}, lines 657--680. The start in lines
429--449 requires the core bound, mark inclusion, the region size
inequality, the sample size and Fourier bounds, and the star outcome,
all obtained above. Its loss bound is $30\Lambda$. The execution in
lines 492--521 uses the expanded batches just checked and a repair
budget at most $14s+6(30\Lambda)\le200\Lambda$. The required room
follows from $\Lambda=o(mp^{10})$, since the path menu probability is
$(3/4)^{160}(p/3)^{10}$ (\texttt{DenseWideRepair}, line 473).
The star step preserves the core labels, and the agreement obtained
at line 514 of \texttt{DensePathBranch} preserves the entire initial
placement. We obtain a rainbow injection
$g\colon S\to\Z_m$ on the expanded region $S$ omitting precisely
$v, l_1, l_2$ and the three gaps (indices $2, 4, 6$) of each run, with
$g(r) = 0$, the labels at indices $1, 3, 5, 7$ equal to the head label
plus $0,2,4,6$, and every head label in $X\cup Y$. The expense,
defined as the number of used labels in $Y$ plus the number of used
colours in $Z\cup(Z+2)$, is at most $200\Lambda$
(\texttt{DenseLaneRepair}, lines 439--447).

Set
\[
  C_0 = C_2(S), \quad
  x = t, \quad
  y = 2t, \quad
  c = C_0 + 3t, \quad
  z = c - g(u).
\]
Request $x, y, z \in Y$ (slopes $1, 2, 3$) and request in $Z$ the five
forms
\[
  x + g(a_1), \quad
  y + g(a_2), \quad
  z + g(h_1), \quad
  z + g(h_2), \quad
  c = z + g(u).
\]
The first two $Z$-forms have slopes $1$ and $2$; the last three have
slope $3$ with intercepts $C_0 - g(u) + g(h_1)$,
$C_0 - g(u) + g(h_2)$ and $C_0 - g(u) + g(u)$, whose pairwise
differences are outside $\{0, 2, -2\}$ by the initial core choice. By
\cref{lem:dense-path-sample}, choose $t \in \Z_m$ placing these forms
in $Y$ and $Z$ while avoiding the set
\[
  (g(S)\cap Y)\ \cup\
  \bigl(\{g(a)+g(b):ab\in E(H[S])\}\cap (Z\cup (Z+2))\bigr).
\]
Its size is bounded by the expense. A label may coincide with a colour,
as happens for $z=c$ when $g(u)=0$.
Assign $f(l_1) = x$, $f(l_2) = y$ and $f(v) = z$. The four new edge sums
are pairwise distinct and fresh, and $c$ remains unused. Since $l_1, l_2$
have degree $1$ and $v$ has degree $2$ in $H$, the invariant
$C_2$ updates to
\[
  C_2(S \cup \{l_1, l_2, v\}) = C_0 + x + y = C_0 + 3t = c = g(u) + z.
\]
The total reserve expense is at most $200\Lambda + 7 \le 204\Lambda$ for
large $m$.

This gives the state of \texttt{DensePathState}, lines 565--573.
The base is covered, the four slots $1,3,5,7$ of each run have the
required shifts, the head labels lie in $X\cup Y$, the root is a
non-head vertex of the base labelled zero, and $c$ is unused.
The size error is at most $m^{3/5}$ for each model set and the number
of runs is $M/3$, as required in \texttt{DensePathBranch}, lines
239--282.

We retain the agreement on the base in that closing argument. In
\texttt{DensePathState}, lines 442--469 and 507--533, the old labels
are exactly the labels on the base. The final filling lemma
(\texttt{DensePathInventory}, lines 209--222) returns a rainbow
bijection $f\colon V(H)\to\Z_m$ agreeing with all those labels,
although the outer theorem states only existence. Thus $f(u)=g(u)$ and
$f(v)=z$. Only indices $2,\dots,6$ can be relabelled. They have degree
two, so $C_2$ stays equal to $c$. Hence the unique missing sum is
$c=f(u)+f(v)$,
proving~\eqref{eq:target-missing} and completing the proof of
\cref{thm:dense}. \qed

\section{The spread leaf-count regime}\label{sec:spread}

We now prove \cref{thm:spread}. Write $m = |E(T)|$, $G = \Z_m$,
$D = 10^{11}$, $w = m^{1/D}$, $r = \lfloor w\rfloor + 1$, and
$I = I(T) \le m / w^{100}$, with non-increasing leaf counts
$b_1 \ge \dots \ge b_I$ and $p \le I$ satisfying $p \to \infty$ and
$p b_p \ge 2m / w$. As before, we construct injections
$f_A \colon A \to G$ and $f_B \colon B \to G$ with all edge sums
distinct in $G$. In this sum labelling, exactly three labels occur
twice, once in each part, and two residues are omitted. Choosing the
two omitted residues will let us prescribe their sum for every modulus.

\subsection{Selecting three cross-part repetitions}

Let $S_T$ be the skeleton of $T$ on $I$ vertices. We first choose a
bipartition class $A$ having at least $I/3$ skeleton vertices and at
least three leaves of $T$ attached to vertices of $A$. Indeed, let $A_1$
be the class with $|V(S_T) \cap A_1| \ge I/2$. If $A_1$ has fewer than
three attached leaves of $T$, then at most two vertices of
$V(S_T) \cap A_1$ can be leaves of $S_T$, so every other vertex in
$V(S_T) \cap A_1$ has skeleton degree at least $2$. Summing skeleton
degrees over $A_1$ gives
$I - 1 \ge 2(|V(S_T) \cap A_1| - 2) + 2 = 2|V(S_T) \cap A_1| - 2$, so
$|V(S_T) \cap A_1| \le (I + 1)/2$ and the opposite class has at least
$(I - 1)/2 \ge I/3$ skeleton vertices (as $I \ge p \to \infty$) and
$(m + 1 - I) - 2 \to \infty$ attached leaves.

Select three leaves $\ell_1, \ell_2, \ell_3$ of $T$ whose parents
$u_1, u_2, u_3$ lie in $A$ (parents may coincide). Since
$\sum_{v \in V(S_T) \cap A} \deg_{S_T}(v) = I - 1$, at most $(I - 1)/7$
vertices of $V(S_T) \cap A$ have skeleton degree at least $7$. As
$I/3 - (I - 1)/7 \to \infty$, we may pick three distinct skeleton
vertices $v_1, v_2, v_3 \in A \setminus \{u_1, u_2, u_3\}$ each having
skeleton degree at most $6$. Temporarily delete $v_1, v_2, v_3$ from
$S_T$, leaving a forest $F$ of order $I - 3$.

For each non-leaf $i \in \{1,\dots,I\}$, let $q_i$ denote its number of
remaining adjacent leaves after removing $\ell_1, \ell_2, \ell_3$. Call
a non-leaf $i$ \emph{active} if $q_i \ge w^{64}$. Every vertex among the
top $p$ is active, since
\begin{equation}\label{eq:spread-active}
  q_i \ge b_p - 3 \ge \frac{2m}{wp} - 3 \ge \frac{m}{wp} \ge w^{99}
\end{equation}
for large $m$ (as $p \le I \le m/w^{100}$).

\subsection{Palette-core labelling of the skeleton forest}

Root each component of $F$. Mark all vertices among the top $p$ that
remain in $F$ (at least $p-3$ vertices), and repeatedly mark any
unmarked vertex having at least two marked children. Its marked
children lie in different components of the forest induced by the
marks, so each addition reduces the number of such components.
Consequently there are at most $2p$ marks at termination, and every
unmarked vertex has at most one marked child. In the induced forest
on the marks the degree sum is less than $4p$. Hence at most $4p/9$
marks have degree at least $9$ there, leaving at least
$p-3-4p/9$ original top-$p$ marks of induced degree at most $8$.
Passing to the larger intersection with one bipartition class of
$T$, select $4 D k_0$ such original marks, where
$k_0 = \lfloor p / (32D)\rfloor$ (valid since
$\frac{1}{2}(5p/9 - 3) \ge p/8 \ge 4 D k_0$ for large $p$). Partition
these $4 D k_0$ selected vertices into $k_0$ disjoint ordered quadruples
for each digit $0 \le a < D$. Let $\mu$ be the uniform probability
distribution supported on these $4 D k_0$ selected vertices (and zero
elsewhere), so its maximum weight satisfies
\[
  M_{\max} = \frac{1}{4 D k_0} \le \frac{16}{p}
\]
for sufficiently large $p$.

For each digit $0 \le a < D$, set $d_a = r^a \bmod m$. For $x, h \in G$,
write $S(x,h) = \{x + th : 0 \le t \le r\} \subseteq G$, and put
$B_0 = 1 + 144D$. We use the
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/Segments.lean#L159}{bad-increment estimate}
of~\citep{Buc26}. Outside a single bad set of size at most
$D r^2(2r+1) \le m/8$, every increment $h \in G$ is \emph{safe},
meaning that each $S(x,h)$ meets every $S(y,d_a)$
($0 \le a < D$, $x,y\in G$) in at most one point.
Consider the family of difference probes
$S(x, d_a) - S(0, h)$ as $0 \le a < D$ and $x, h \in G$ vary; taking
$h = 0$ shows that this family includes all translates of every digit
segment $S(x, d_a)$ and its reflection $-S(x, d_a)$.

For large $m$ we have $2(36|F|+1040)\le m$, $2D+1<m^2$ and
$\log w\ge1$. The probe bound for sets of size at most $(r+1)^2$ is
\[
  \frac{36 w |F| (r + 1)^2}{m} + \frac{144 \log m}{\log w} \le B_0
\]
since $|F| \le m / w^{100}$ and $\log m / \log w = D$. The selected
vertices are independent in $F$ because they belong to one part.
Thus the \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/RemainingCases.lean#L280}{joint labelling theorem}
of~\citep{Buc26} applies to $F$ with these marks, quadruple slots,
digit steps, bad set, uniform slot weights $\mu$ and auxiliary slope
zero. Its \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteCoreTail.lean#L285}{estimates}
give an injection $f \colon V(F)\to G$ with pairwise distinct edge
sums on $F$ and the following properties.
\begin{enumerate}
\item At most $B_0$ labels of $f(V(F))$ fall in any difference probe
$S(x,d_a)-S(0,h)$.
\item For every ordered quadruple $(i_0,i_1,i_2,i_3)$ assigned to
digit $a$, the labels $s_t=f(i_t)$ satisfy
\begin{equation}\label{eq:quadruple}
  (s_1 - s_0) + (s_3 - s_2) = d_a \quad \text{in } G,
\end{equation}
with both increments $s_1-s_0$ and $s_3-s_2$ safe.
\item Call a possible leaf label a \emph{row} and an edge sum a
\emph{column}. Let $R,C\subseteq G$ be the sets of labels and edge
sums initially used on $F$, and put $s_i=f(i)$ on the support of
$\mu$. For every digit segment $S=S(x,d_a)$ we have
\begin{equation}\label{eq:seg-bounds}
\begin{aligned}
  &\max\biggl(\sum_{y \in S \setminus R} \sum_i \mu_i \ind_C(y + s_i),\ 
  \sum_{y \in S} \sum_i \mu_i \ind_R(y - s_i)\biggr) \\
  &\qquad \le \frac{16 w (r + 1) |F|}{m} + 1312 D B_0 M_{\max}
  = O_D(w^{-98} + p^{-1}).
\end{aligned}
\end{equation}
\end{enumerate}
Notice that restricting the first sum in~\eqref{eq:seg-bounds} to live
rows $y \in S \setminus R$ is monotonic: enlarging $R$ can only shrink
the domain of summation.

\subsection{Inserting the three repetitions and two omitted residues}

We now reinsert $v_1, v_2, v_3$ one by one, simultaneously assigning
$f(\ell_j) = f(v_j)$ for $j = 1, 2, 3$. When placing $v_j$, its at most
six skeleton neighbours together with $u_j$ are all distinct, already
labelled vertices (as $u_j, v_j \in A$, so $u_j$ is not a skeleton
neighbour of $v_j$). Since their labels are distinct, the up to seven
new edge sums induced by any candidate label for $v_j$ are mutually
distinct. Avoiding already used labels and already used edge sums
forbids $O(I)=o(m)$ choices. We obtain a rainbow labelling that is
injective on each part separately, repeating only the three labels
$f(v_j)$ across opposite parts.

Next, choose two distinct residues $h_1, h_2 \in G \setminus f(V(S_T))$
satisfying
\begin{equation}\label{eq:two-holes}
  h_1 + h_2
  = \sum_{i \in V(S_T)} (\deg_T(i) - 1) f(i)
    + \sum_{j=1}^3 f(v_j)
  \quad \text{in } G.
\end{equation}
Denoting the right-hand side by $\Sigma$, we need
$h_1 \notin f(V(S_T))$, $\Sigma - h_1 \notin f(V(S_T))$, and
$2 h_1 \neq \Sigma$ in $G$. Because $2 h_1 = \Sigma$ has at most two
solutions in $\Z_m$, at most $2I + 2 = o(m)$ values of $h_1$ are
excluded, so such a distinct pair $\{h_1, h_2\}$ exists.

Update $R = f(V(S_T)) \cup \{h_1, h_2\}$ and let $C$ consist of all
$I - 1$ skeleton edge sums together with the three special leaf edge
sums $f(u_j) + f(v_j)$ ($j = 1,2,3$). Then $|R| = |C| = I + 2$. Put
$U = G \setminus R$ and $V = G \setminus C$. The remaining unlabelled
vertices of $T$ are precisely the ordinary pending leaves, numbering
$(m + 1) - I - 3 = m - I - 2 = |U| = |V| = \sum_{i=1}^I q_i$. Moreover,
each non-leaf $i$ appears in $\deg_T(i) - q_i$ edges already embedded
(all its skeleton edges plus any special leaf edges attached to it),
while the three duplicated labels $f(v_j)$ contribute $\sum_{j=1}^3
f(v_j)$ to $\sum C$. Hence
\begin{align*}
  \sum_{y \in V} y - \sum_{x \in U} x
  &= \sum_{x \in R} x - \sum_{y \in C} y \\
  &= h_1 + h_2 + \sum_{i=1}^I f(i)
     - \sum_{i=1}^I (\deg_T(i) - q_i) f(i)
     - \sum_{j=1}^3 f(v_j) \\
  &= \sum_{i=1}^I q_i f(i)
\end{align*}
by~\eqref{eq:two-holes}. That is,
\begin{equation}\label{eq:balance}
  |U| = |V| = \sum_{i=1}^I q_i,
  \qquad
  \sum_{y \in V} y - \sum_{x \in U} x = \sum_{i=1}^I q_i f(i)
  \quad \text{in } G.
\end{equation}

Set $s_i = f(i)$ for all active vertices $i$. These shifts are injective
and at most $B_1=B_0+3$ of them lie in any difference probe. Adding at
most $5$ rows to $R$ and at most $21$ columns to $C$ increases either
sum in~\eqref{eq:seg-bounds} by at most $21 M_{\max} B_1$, because each
newly excluded site tests membership of $s_i$ in a translate of
$S(x, d_a)$ or $-S(x, d_a)$.

\subsection{Randomised placement of inactive leaf groups}

Every inactive non-leaf $i$ has $q_i < w^{64}$, so the total number of
leaves attached to inactive parents is at most
$I w^{64} \le m / w^{36}$. We embed these leaves one at a time: at each
step, for a leaf at inactive parent $i$, choose uniformly at random a
row $z \in U$ such that $z + f(i) \in V$, assign label $z$ to the leaf,
and remove $z$ from $U$ (adding it to $R$) and $z + f(i)$ from $V$
(adding it to $C$). Since $|R| = |C| \le I + 2 + m/w^{36} \le
2m / w^{36} < m / 4$, at least $m / 2$ valid choices of $z$ exist at
every step. Removing $(z, z + f(i))$ subtracts $f(i)$ from both sides
of~\eqref{eq:balance}, preserving the size and sum balance for the
remaining pending leaves.

\begin{lemma}\label{lem:spread-inactive}
There exists an outcome of the inactive-leaf placements such that, after
restricting to active vertices, \eqref{eq:balance} holds,
$|R| = |C| \le 2m / w^{36}$, and both sums in~\eqref{eq:seg-bounds}
remain $O_D(w^{-16} + p^{-1})$ for all $0 \le a < D$ and $x \in G$.
\end{lemma}

\begin{proof}
Fix one of the $2Dm$ segment sums in~\eqref{eq:seg-bounds} (either the
$C$-sum or the $R$-sum for a fixed $S=S(x,d_a)$).
Let $u$ be the new column for the first sum or the new row for
the second. The increase at step $t$ is at most
$Z_t=\sum_i\mu_i\ind_S(u\pm s_i)$, with the minus sign for a
column and the plus sign for a row. This upper bound drops the
live-row restriction. Since every translate of $\pm S$ is a difference
probe, at most $B_1$ shifts contribute, so
$0\le Z_t\le L:=M_{\max}B_1$. Because at least $m/2$ choices of $z$
are equally likely at step $t$, each site $u \in G$ is selected with
conditional probability at most $2/m$, giving conditional expectation
\[
  \E[Z_t \mid \mathcal{F}_{t-1}]
  \le \frac{2}{m} \sum_{u \in G} \sum_i \mu_i \ind_S(u \pm s_i)
  = \frac{2 |S|}{m}
  \le \frac{2(r+1)}{m}.
\]
Here we use $|S|\le r+1$, allowing repeated progression terms.
By convexity of $x \mapsto w^{x/L}$ on $[0,L]$, we have
$w^{Z_t / L} \le 1 + (w - 1) Z_t / L$, whence
\[
  \E[w^{Z_t / L} \mid \mathcal{F}_{t-1}]
  \le 1 + \frac{(w - 1) \cdot 2(r + 1)}{m L}
  \le \exp\biggl(\frac{2(w - 1)(r + 1)}{m L}\biggr).
\]
Writing $X = \sum_t Z_t$ over the at most $m / w^{36}$ steps and setting
$A_0 = 2(r + 1) / w^{36}$, iterating expectations gives
$\E[w^{X/L}] \le \exp((w - 1) A_0 / L)$. For $\log w \ge 1$ (so
$w - 1 - w \log w \le 0$), Markov's inequality yields
\[
  \Prb(X > w A_0 + 4 D L)
  \le w^{-4D} \exp\biggl(\frac{A_0}{L}(w - 1 - w \log w)\biggr)
  \le w^{-4D} = m^{-4}.
\]
By a union bound over all $2Dm$ tests, the probability that any test
exceeds $w A_0 + 4DL = O_D(w^{-34} + p^{-1})$ is at most
$2Dm^{-3} = o(1)$. Combining this with~\eqref{eq:seg-bounds} and the
$21 M_{\max} B_1$ increment from the previous step completes the proof.
\end{proof}

\subsection{Completing the active leaves via reserve cycles and rounding}

Fix an outcome from \cref{lem:spread-inactive}, and restrict all indices
to active vertices. We seek a bijection between $U = G \setminus R$ and
$V = G \setminus C$ pairing each row $x \in U$ with a column
$y = x + s_i \in V$ so that each active type $i$ appears exactly $q_i$
times. We use the reserve and matching lemmas of~\citep{Buc26}
directly on the live sets. The tree-specific step is the calculation
of the inventories and displacement in~\eqref{eq:balance}. In
particular, no rainbow bijection of the entire vertex set is assumed.

\paragraph{Reserve placement.}
We have $r^D > m$, both increments in every quadruple are safe, the
quadruple identities~\eqref{eq:quadruple} hold, and
$q_i \ge w^{64}$, $\sum q_i \le m$, and $q_i \ge m \mu_i / (16 w)$
(the last inequality follows on $\operatorname{supp}(\mu)$ from
\eqref{eq:spread-active} and $M_{\max}\le16/p$).
The distribution $\mu$ is exactly the
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteGroupModel.lean#L639}{distribution on types}
obtained by sampling one quadruple slot uniformly among all slots.
The catalogue cost is $O_D(r(1+\log m))=o(w^2)$ uniformly over
catalogue parameters at most $m$, hence eventually at most $w^2/64$.
The \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteBuildCatalogue.lean#L795}{reserve lemma}
of~\citep{Buc26} now supplies alternating cycles with baseline
type counts $t_i\le q_i/w^{21}$. Once placed, they allow any integer
adjustment vector $e=(e_i)$ on the active vertices
satisfying
\begin{equation}\label{eq:switch-cond}
  \sum_i e_i = 0, \qquad
  \sum_i e_i s_i = 0 \text{ in } G, \qquad
  |e_i| \le \lfloor q_i / w^{24}\rfloor
\end{equation}
to be added to the baseline counts by switching a subset of
cycles. The two alternating matchings of each cycle use the same
rows and columns, and all their edges satisfy the required shifts.

Use $R,C$ as the two initial exclusions in the
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteLeafTail.lean#L479}{translation lemma}
of~\citep{Buc26}. We have $|R|=|C|\le2m/w^{36}$, $r\le2w$,
$8(8D+12)\le w$, $\log w\ge1$ and $2D<m^2$. The shifts are
injective and at most $B_1$ of them lie in any difference probe.
This places the cycles disjointly inside $U\times V$. By the
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteBuildCatalogue.lean#L740}{inventory property}
the baseline matching occupies $\sum_i t_i\le m/w^{21}$ distinct
rows and as many distinct columns, avoiding both initial exclusions.
The score estimate in the translation lemma bounds the increase in
either sum in~\eqref{eq:seg-bounds} after deleting these rows and
columns by
\[
  \frac{2 w (r + 1)}{w^{21}} + 4 D (8D + 8) M_{\max} B_1
  = O_D(w^{-19} + p^{-1}).
\]

\paragraph{Fractional weights, rounding and switching.}
Let $U' \subseteq U$ and $V' \subseteq V$ be the remaining live sets;
their common excluded size is $b \le 2m/w^{36} + m/w^{21} \le m/w^{20}$,
and $|U'| = |V'| = m - b = \sum_i (q_i - t_i)$. Choose
$\delta = C_D (p^{-1} + w^{-16})$ dominating both sums
in~\eqref{eq:seg-bounds} with the updated exclusions. Let
$K=2+16D^2$ and $L=4+8D(r-1)$. We check the
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteFinishPreliminary.lean#L516}{path budget}
explicitly. As $D$ is fixed, $p\to\infty$ and $r\le 2w$, eventually
\[
  2(2+4D)\delta\le\tfrac14,\qquad
  4K\left(\delta+\frac{r+1}{w^{20}-1}\right)\le\tfrac14.
\]
The second inequality covers every excluded size $b\le m/w^{20}$
since $b/(m-b)\le1/(w^{20}-1)$. Also $8K(r+1)\le w^2$,
$1\le L\le w^2$, $w\ge64$ and $\log(8m)\le w$ for large $m$.

Enumerate $U'$ and $V'$ bijectively by a common index set of size
$m-b$. Apply the \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteFinishPreliminary.lean#L309}{path lemma}
of~\citep{Buc26} with these enumerations, the digit identities
\eqref{eq:quadruple} and the two updated segment bounds. It gives
paths on legal live edges of length at most $L$, with uniform row
mass. At each type $i$ and site $x$, the combined mean load from the
two sides is at most $w^2\mu_i$. For each start, weight its load by the
$\mu$-mass of the shifts missing at this row or column. The combined
weighted load is at most $\mu_i/4$ there, and at most $bw^2\mu_i$
when summed over sites for type $i$.

These are the load hypotheses of the
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteWeightsFromPaths.lean#L548}{fractional weight lemma}.
We have $\sum_i q_i=\sum_i t_i+m-b$, $t_i\le q_i/w^{21}$ and
$q_i\ge m\mu_i/(16w)$. The resulting weights have all row and
column sums one and type totals $q_i-t_i$. The weight on a pair
$(x,x+s_i)$ is zero off $U'\times V'$ and at least
$\mu_i/(64w)$ on it. For the
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteRoundAndSwitch.lean#L433}{rounding theorem}
the row-side mean load alone is bounded by the combined load above.
Both logarithmic bounds follow from $\log(8m)\le w$, since the live
size and the number of active types are at most $m$. Also $m-b>2$,
$q_i\ge w^{64}$ and $t_i\le q_i$. We thus obtain a perfect matching
between $U'$ and $V'$ whose type counts $a_i$ satisfy
\[
  |a_i - (q_i - t_i)| \le \lfloor q_i / w^{24}\rfloor.
\]
Put $e_i = q_i - t_i - a_i$. Together, the baseline reserve cycles and
this matching cover all of $U$ and $V$, so
$\sum_i (t_i + a_i) = |U| = \sum_i q_i$ and
\[
  \sum_i (t_i + a_i) s_i
  = \sum_{y \in V} y - \sum_{x \in U} x
  = \sum_i q_i s_i
  \quad \text{in } G
\]
by~\eqref{eq:balance}. Consequently $e$ satisfies~\eqref{eq:switch-cond}.
Switch the reserved cycles to realise $e$, achieving exact counts
$t_i + e_i + a_i = q_i$ for every active vertex $i$. Assign the $q_i$
matched rows of type $i$ arbitrarily to the $q_i$ remaining leaves of
vertex $i$. Every residue in $G$ appears once as an edge sum, the two
holes $h_1, h_2$ remain unused, and only the three labels $f(v_j)$
repeat across opposite bipartition classes. Negating the labels on $A$
completes the proof of \cref{thm:spread}. \qed

\section{The finite-hub regime}\label{sec:hubs}

We now prove \cref{thm:hubs} by a completely elementary integer
construction. Let $h \ge 1$ be fixed, and let $(T_k)$ be a sequence of
trees with $m = m_k \to \infty$ edges containing $h$ hubs whose
adjacent-leaf counts satisfy $q_j / m \to \lambda_j > 0$ with
$\sum_{j=1}^h \lambda_j = 1$. By passing to a subsequence of any
hypothetical counterexamples, we may assume that the partition of the
$h$ hubs between the two bipartition classes $A$ and $B$ is fixed. All
implicit constants in $O(\cdot)$ notation may depend on $h$ and the
limiting profile $(\lambda_1,\dots,\lambda_h)$. A \emph{colour}
again means an edge sum. The use of opposite shifts and interval
rotations is inspired by the hub construction in~\citep{Buc26}.

\subsection{Hubs in both bipartition classes}\label{sec:hubs-both}

Suppose that at least one hub lies in $A$ and at least one hub lies in
$B$. Delete all leaves adjacent to the $h$ hubs; the remaining subtree
(the \emph{core}) has order $u=o(m)$. Among pairs of hubs on
opposite sides, choose $a\in A$, $b\in B$ of minimum distance and
assign $f(a)=f(b)=0$. The path between them has no internal hub,
since such a hub and the endpoint in the other part would be closer.

We first ensure that colour $0$ is realised on an edge of the core. If
$ab \in E(T)$, colour $0$ is already used. Otherwise, the unique path in
the core between $a$ and $b$ has odd length at least $3$ and therefore
contains an edge $a' b'$ with $a' \in A \setminus \{a\}$ and
$b' \in B \setminus \{b\}$; set $f(a') = 1$ and $f(b') = -1$ (giving
colour $0$). Give the remaining $h-2$ hubs distinct magnitudes
$5^1,\dots,5^{h-2}$ with positive signs in $A$ and negative signs in
$B$. Each induced edge has one endpoint in each part. Its colour
determines the signed digits of its balanced base-$5$ expansion.
For a nonzero colour these digits identify both endpoints, with
a missing sign denoting the zero label in that part. Cancellation
between nonzero labels can occur only on $a'b'$ when it is present.
Consequently the induced colours are distinct, and exactly one edge
has colour zero, either $ab$ or $a'b'$.

Order the remaining unlabelled core vertices parent-first within each
component, so each vertex has at most one already-labelled neighbour
outside the prescribed set. Give each of these vertices a
fresh magnitude in $[1,Cu]$ with positive sign in $A$ and negative
sign in $B$. Each of the at most $h+3$ already-labelled neighbours
forbids at most $u$ choices via existing colours. Previously used
magnitudes forbid at most $u$ more, and new colours are mutually
distinct since the labelled neighbours are in the same part.
Taking $C=5^h+h+5$ suffices. All core labels and colours are then
in $[-Cu,Cu]$, the two core label sets meet only at $0$, and every
hub label has absolute value at most $D_0=5^h$.

Reserve the interval $[-2Cu - 4D_0,\, 2Cu + 4D_0]$ around $0$ on the
cyclic group $\Z_m$. Because the principal hubs have linear quotas
$q_a, q_b = \Theta(m)$, for sufficiently large $m$ we may place outside
this reserved interval $h - 2$ pairwise disjoint colour intervals of
lengths $q_j$ for the non-principal hubs, separated from one another and
from the reserved interval by gaps of at least $4D_0 + 1$. For each
non-principal hub $x$ and each colour $c$ in its assigned interval, give
a leaf of $x$ the label $c - f(x)$. Since $|f(x)| \le D_0$, the
resulting translated label intervals avoid $[-Cu, Cu]$ (hence all core
labels) and remain pairwise disjoint across all non-principal hubs (with
gaps of at least $2D_0 + 1$).

Finally, every remaining unused colour $c \in \Z_m$ must be assigned to
a leaf of $a$ (taking $B$-label $c$) or a leaf of $b$ (taking $A$-label
$c$). At least one of these two choices is always valid:
\begin{itemize}
\item If $c \in [-Cu, Cu]$, then $c \neq 0$ (colour $0$ is already used
in the core). If $c > 0$, then $c$ is absent from the negative $B$-core
labels and from all translated intervals, so $a$ accepts $c$; if
$c < 0$, symmetrically $b$ accepts $c$.
\item If $c \notin [-Cu, Cu]$, then $c$ misses all core labels and can
lie in at most one translated label interval (since those intervals are
pairwise disjoint), so at most one of $a, b$ is forbidden.
\end{itemize}
Moreover, a remaining colour $c$ has one of $\{a,b\}$ forbidden only if
$c$ lies in $[-Cu, Cu]$ or in the overhang of a translated interval
beyond its own colour interval (at most $2 D_0$ residues per
non-principal hub). Thus at most $O(u + 1) = o(m)$ remaining colours are
forced to one principal hub. Assign these first, since each principal
quota is linear in $m$. There are $q_a+q_b$ unused colours before this
assignment, one for each unlabelled leaf. Divide the remaining colours
arbitrarily to meet both quotas. This gives the required sum labelling.

\subsection{All hubs in one bipartition class}\label{sec:hubs-one}

Assume now that all $h \ge 1$ hubs lie in $A$; denote the hub set by
$H \subseteq A$ and call vertices of $A \setminus H$ \emph{light}.
Choose a hub $r \in H$ of largest limiting share $\lambda_r$, and set
$x_r = 0$. Write $x_a$ for the label (or \emph{shift}) of $a \in A$ and
$y_b$ for the label of $b \in B$. Delete all $B$-leaves of $T$ to form
the \emph{core} $C$, retaining all of $A$ (including leaves of $T$ that
lie in $A$). Note that every vertex of $B \cap V(C)$ has degree at least
$2$ in $C$. Writing $q_a$ for the number of removed $B$-leaves adjacent
to $a \in A$, put
\[
  u = |V(C)| + \sum_{a \in A \setminus H} q_a = o(m).
\]
If $C = \{r\}$, then $T$ is a star centred at $r$; assigning $x_r = 0$
and $0, 1, \dots, m - 1$ to its leaves finishes immediately. Assume
therefore that $|V(C)| \ge 2$.

We label all vertices of $C$ and all $B$-leaves of
$A\setminus\{r\}$ by integers. We require injectivity separately on
$A$-labels, $B$-labels and edge colours, with each of the three sets
having span strictly less than $m$. We also require \emph{every used
$B$-label to be realised as a colour}. Then reducing modulo $m$
preserves injectivity on each part and on colours, and
assigning the remaining unused colours verbatim as labels of the leaves
of $r$ (each contributing shift $x_r = 0$) completes the labelling.
Notice that any already paid colour $c$ that is unused as a $B$-label
can initiate a \emph{walk}: giving a leaf of $a \in A$ label $c$ pays
the new colour $c + x_a$, which in turn can serve as the next leaf label
if fresh.

\paragraph{Hub shifts.}
For $h = 1$, only $x_r = 0$ is prescribed. For every $h \ge 2$, choose a
hub $p \in H \setminus \{r\}$ minimising the limiting share $\lambda_p$,
assign the remaining $h - 2$ hubs (if any) distinct negative shifts
$-d_j$ with $\{d_j\} = \{1, \dots, h - 2\}$, and define
\begin{equation}\label{eq:hub-P}
  P = 1 + \left\lfloor \frac{\sum_j d_j \lambda_j}{\lambda_p} \right\rfloor,
  \qquad x_p = P, \qquad
  D = P \lambda_p - \sum_j d_j \lambda_j.
\end{equation}
When $h = 2$ the sum is empty, giving $P = 1$, $x_p = 1$, and
$D = \lambda_p$. For every $h \ge 2$ these parameters satisfy:
\begin{itemize}
\item $P > \max_j d_j$ whenever $h \ge 3$ (since $\lambda_j \ge \lambda_p$
for every $j$, so $\sum_j d_j \lambda_j / \lambda_p \ge \sum_j d_j \ge
\max_j d_j$);
\item $0 < D \le \lambda_p$ (directly from the floor definition of $P$);
\item $(P - 1) D / P < \lambda_r$ (since $D \le \lambda_p \le \lambda_r$
and $(P - 1)/P < 1$).
\end{itemize}
Thus for $h\ge2$ all hub shifts are fixed constants in $(-P,P]$.

\paragraph{Core decomposition and pairing.}
Root $C$ at $r$; every $B$-vertex of $C$ has at least one $A$-child.
Select one neighbour $b_0$ of $r$ in $C$, and form a bounded set-aside
list of $B$-vertices as follows:
\begin{enumerate}
\item Always set aside $b_0$. Every other $B$-neighbour of $r$ in $C$
is called a \emph{singleton $B$-vertex} (its label is automatically paid
by its edge to $r$).
\item Among the $B$-vertices of $C$ not adjacent to $r$, set aside every
vertex having no light child. Each such vertex has a distinct hub child
in $H \setminus \{r\}$, so at most $h - 1$ vertices are set aside here.
\item If an odd number of non-neighbours of $r$ remain, set aside one of
minimum depth, called $b_*$, and reserve one light child of $b_*$ as a
positive singleton shift. When $h = 1$, every non-neighbour has a light
child, so $b_*$ has depth $3$; in that case choose $b_0$ to be the
ancestor of $b_*$ at depth $1$, and let $a_*$ be the intervening light
vertex on the path from $b_0$ to $b_*$.
\end{enumerate}

For each remaining non-neighbour of $r$, choose one light child as its
\emph{marker}. Sort the markers in non-increasing order of $q_a$ and
pair them consecutively. Each pair of markers, together with its two
$B$-parents, forms one \emph{marker group}: if the two markers receive
shifts $+t$ and $-t$, we will give their respective $B$-parents labels
$s$ and $s + t$, so that their marker edges pay each other's labels
($s + t$ and $(s + t) - t = s$).

If $b_0$ has a light child, reserve one as a positive singleton shift
(choosing $a_*$ when $h = 1$ and $b_*$ is present; note that for
$h = 1$, $b_0$ always has a light child). Sort all remaining unreserved
light non-markers in non-increasing order of $q_a$ and pair them
consecutively into \emph{light pairs} with shifts $+t, -t$, leaving at
most one unpaired light vertex as a positive singleton shift. In every
pair (marker or non-marker), assign the positive sign $+t$ to the vertex
with the larger quota $q_a$ (breaking ties arbitrarily). Each reserved
or unpaired singleton shift forms a group of size $1$, and each
singleton $B$-neighbour of $r$ forms a group of size $1$.

\begin{lemma}[Greedy scalar and ordinary-group choices]\label{lem:hubs-scalar}
There exist positive integers $t$ (one for each marker group, light
pair, and singleton light shift) and integer labels $s$ (one for each
marker group and singleton $B$-vertex) such that, for constants
$C_1,C_2$ depending only on $h$ and the limiting shares,
\begin{enumerate}
\item all light shifts have distinct magnitudes across groups, with odd
magnitudes when $h = 1$, and magnitudes strictly greater than $P$ when
$h \ge 2$;
\item the $i$-th pair in either quota-sorted list has magnitude at most
$C_1 i$, and each of the boundedly many singleton shifts has magnitude
$O(1)$;
\item putting $W = C_2 u$ (exceeding all absolute shifts and $|V(C)|$),
the ordinary $B$-vertices (those in marker groups and singleton
$B$-neighbours of $r$) have distinct $B$-labels and pairwise distinct
incident colours, all lying in $[-12W, -7W]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Temporarily remove all set-aside $B$-vertices and all hubs $H$, keeping
the groups defined above. Each group has at most four vertices, so any
$l$ groups span at most $4l$ tree edges (counting internal edges).
Construct an initial priority list placing the boundedly many singleton
shifts first, interleaving the two quota-sorted pair lists, and
appending the singleton $B$-vertices. Build an assignment ordering
backwards: when $l$ groups remain, by the degree-sum bound at least one
group among the last $\lceil l/2\rceil$ in priority order has at most
$16$ edges to the remaining $l - 1$ groups. Placing it at step $l$
ensures that every group has at most $16$ edges to earlier groups in the
forward ordering, and a group of initial priority $j$ appears at step at
most $2j$, since at its removal its rank in the remaining list is
at least $\lfloor l/2\rfloor+1$ and at most $j$.

Reinsert the hubs with their fixed shifts. At most $L=20+4h$ edges
are fixed at each step, counting the edges to earlier groups, at most
three internal edges and at most $4h$ edges to hubs. Write $P_0=P$
for $h\ge2$ and $P_0=0$ for $h=1$. Fix in advance
\[
  K=8L^2+P_0+2,\qquad C_1=10K,\qquad C_2=2K,\qquad W=C_2u.
\]
We will use $t\le Kl$ at step $l\le |V(C)|\le u$, so $W$ exceeds
all absolute shifts. Each singleton shift appears in the first six
steps, since there are at most three in the initial priority list.
The $i$-th pair in either list appears by step $2(3+2i)\le10i$,
as required for (ii).

At step $l$, first choose $t$ if the group contains
light vertices. Edges from the new $A$-vertex or pair ($\pm t$) to
earlier $B$-vertices produce colours $y \pm t$, which are formally
distinct across edges by injectivity of earlier $B$-labels and because
each sign appears on at most one new $A$-vertex. If the group is a
marker group with $B$-labels $s$ and $s + t$, the colours relative to
$s$ at the first parent are $x$ (from earlier $A$-neighbours, all
nonzero because neither parent neighbours $r$), $t$ (its marker), and
possibly $-t$ (if the second marker happens to be its tree parent); at
the second parent they are $t + x$ (earlier $A$-neighbours, $x \neq 0$),
$0$ (its marker), and possibly $2t$ (if the first marker is its parent).
These expressions are distinct as formal functions of $t$.
Equal slopes have distinct constant terms since earlier shifts
are distinct and nonzero.

Require the colours $y\pm t$ at old $B$-vertices to avoid old
colours and one another. Also require the colours relative to $s$
at the new parents to be mutually distinct. Each equality rules out
at most one $t$. There are at most $L(l-1)$ old colours and at most
$L$ new edges. Including the avoidance of used magnitudes, at most
$L^2(l-1)+2L^2+l-1\le3L^2l$ integers are forbidden. Thus a permitted
$t\le Kl$ exists even with the oddness condition for $h=1$ or the
lower bound $t>P$ for $h\ge2$.

In the same step, if a base $s$ is needed, choose it in
$[-10W,-9W]$. At a singleton $B$-vertex the relative colours are
already distinct by the distinct shifts of its earlier neighbours.
Avoid collisions of the new $B$-labels with the old ones and of the
new colours involving $s$ with all colours already fixed, including
those just fixed at old vertices. There are at most $2(l-1)$ old
$B$-labels and $Ll$ fixed colours. Hence at most $(4+L^2)l<W$
choices are forbidden. All ordinary $B$-labels and incident colours
lie in $[-12W,-7W]$.
\end{proof}

\paragraph{Placing paired light leaves and bounding residual costs.}
For each light pair or marker pair with shifts $+t$ and $-t$, match
equal numbers of their pending $B$-leaves in pairs: giving two such
leaves labels $z$ and $z + t$ makes them pay each other's labels. Place
these at most $u$ pairs successively with $z\in[-20W,-14W]$.
The two sites are below $-12W$, and each occupied site rules out
at most two starts, so fewer than $4u$ starts are forbidden.

All remaining light leaves belong to vertices with positive shifts. By
\cref{lem:hubs-scalar}(ii), for either quota-sorted list
$a_1 \ge a_2 \ge \dots$ (padded by zeros), the total step sum of the
unmatched light leaves is at most $C_1$ times
\[
  \sum_{i \ge 1} i (a_{2i - 1} - a_{2i})
  \le \sum_{j \ge 1} j (a_j - a_{j + 1})
  = \sum_{j \ge 1} a_j \le u.
\]
Singleton shifts have magnitude $O(1)$ and at most $u$ leaves, so the
total magnitude of all residual positive light steps, counted with
multiplicity, is $O(u)$.

\paragraph{Handling set-aside vertices when $h = 1$.}
Suppose $h = 1$. Assign $b_0$ label $0$; its incident colours are $0$
(from $r$) and the odd shifts of its children (at least one of which is
positive). If $b_*$ exists, give $b_*$ label $x_{a_*}$ (paid by the edge
$b_0 a_*$). Because every nonzero shift is odd, $b_*$ is not
adjacent to $r$, and $a_*$ has a positive singleton shift with no
negative partner, every incident colour at $b_*$ is even and nonzero.
These colours are distinct and disjoint from those at $b_0$
(which are $0$ and odd
integers) and from all earlier colours in $(-\infty, -7W]$. Whether or
not $b_*$ is present, the greatest colour incident to $\{b_0, b_*\}$
exceeds all $B$-labels placed so far (being positive when $b_*$ is
absent, and at least $2 x_{a_*} > x_{a_*} > 0$ when $b_*$ is present).
Starting from that colour, walk through all residual positive light
steps in any order; every step strictly increases the colour, using
total span $O(u) < m$. Reducing modulo $m$ and assigning the unused
colours to the leaves of $r$ completes the case $h = 1$.

\paragraph{Handling set-aside vertices when $h \ge 2$.}
Now let $h \ge 2$, so the positive hub $p$ has shift $P \ge 1$ and a
linear supply $q_p=(\lambda_p+o(1))m$ of available leaves.
For each set-aside $B$-vertex $b$ let $S_b$ be the set of shifts
of its neighbours. We first dispose of those $b\ne b_0$ for which
$S_b$ contains a negative multiple of $P$.

\begin{lemma}\label{lem:hubs-local}
Let $b \in B \cap V(C)$ be a set-aside vertex other than $b_0$, so that
$S_b \subseteq [-W, W] \setminus \{0\}$. Suppose $S_b$ contains a
negative multiple of $P$, and let $s = \min\{i \ge 1 : -iP \in S_b\}$.
Choose an integer $y$ such that $[y - W, y + W]$ lies strictly below all
previously used $B$-labels and colours. Assigning label $y$ to $b$ and
labels
\[
  y - sP,\ y - (s - 1)P,\ \dots,\ y - P
\]
to $s$ leaves of the hub $p$ produces pairwise distinct new $B$-labels
and pairwise distinct new colours inside $[y - W, y + W]$, with every
new $B$-label realised as a new colour, at a cost of at most $W/P$
leaves of $p$.
\end{lemma}

\begin{proof}
The edge colours at $b$ are $y + S_b$, and the edge colours of the $s$
leaves of $p$ are $y - (s - 1)P, \dots, y - P, y$. By minimality of $s$
and the fact that $0 \notin S_b$, these two sets of colours are
disjoint; hence all new colours are distinct. Every new leaf label
$y - jP$ ($1 \le j \le s - 1$) is paid by the preceding leaf, $y$ is
paid by the leaf $y - P$, and $y - sP$ is paid by the edge at $b$ with
shift $-sP \in S_b$. Clearly $sP \le W$, so $s \le W/P$ and all new
labels and colours lie in $[y - W, y + W]$.
\end{proof}

Apply \cref{lem:hubs-local} successively to each set-aside vertex
$b \neq b_0$ whose shift set $S_b$ contains a negative multiple of $P$,
placing the $j$-th such vertex at $y=-(24+3j)W$ for $j\ge1$ and
removing it from the list. The intervals of radius $W$ are disjoint
and below all ordinary positions and paired leaves. At most $h+1$
vertices were set aside in total, including $b_0$ and the possible
$b_*$. This consumes $O(u)=o(m)$ leaves of $p$ and adds $O(u)$
to the negative span while leaving the region around $0$ untouched.

Next, assign $b_0$ label $0$. Its nonzero incident colours are
$S_{b_0} \setminus \{0\}$. Let $c_0 = \max(S_{b_0} \setminus \{0\})$.
Because $b_0$ has an $A$-child (either a reserved positive light child
with shift $> P$, or a hub child in $H \setminus \{r\}$ with shift
$> -P$), we have $c_0 > -P$ and $c_0 \neq 0$. Moreover $c_0$ is unused
as a $B$-label, and $c_0 + P > \max(0, c_0)$ (so even if $-P < c_0 < 0$,
the first $P$-step skips strictly past $0$ and every colour at $b_0$).

Start a walk at $c=c_0$. Maintain that $c$ is a colour unused as a
$B$-label and $c+P$ exceeds all current $B$-labels and colours.
For each remaining set-aside vertex $b$ other than $b_0$, take $10W$
steps of size $P$ using leaves of $p$, reaching $y=c+10WP$. These
steps use fresh colours, and $y$ is still unused as a $B$-label.
Assign $b$ label $y$. Since $c+P<y-W$, the incident colours
$y+S_b\subseteq[y-W,y+W]$ avoid everything before this progression.
A collision with the incoming progression
$\{c, c + P, \dots, y\}$ would require $0 \in S_b$ or $-kP \in S_b$ for
some $k \ge 1$, both excluded. Set the new active colour to
$c' = y + \max S_b$. Since $b$ has either a hub child or a reserved
positive light child, $\max S_b > -P$ and $\max S_b \neq 0$, so
$c' > y - P$ and $c' \neq y$. Thus $c'$ is unused as a $B$-label, and
the next $P$-step lands at $c' + P > \max(y, c')$, strictly above every
label and colour placed so far. After exhausting the bounded set-aside
list, take one further $P$-step and then traverse all residual positive
light steps in any order. At this point, the greatest colour $c$ is an
unused $B$-label, every used $B$-label is a paid colour, and the entire
construction so far lies in an interval of length $O(u)$ while consuming
only $O(u) = o(m)$ leaves of $p$.

\paragraph{Completing the remaining hub quotas ($h \ge 2$).}
Let $Q_+ = (\lambda_p + o(1)) m$ and $Q_j = (\lambda_j + o(1)) m$ be the
remaining leaf quotas of the hub $p$ and the negative hubs $-d_j$ (empty
if $h = 2$). By~\eqref{eq:hub-P},
\[
  P Q_+ - \sum_j d_j Q_j = D m + o(m) > 0.
\]
For each negative shift $-d_j$, group leaves into blocks consisting of
$P$ leaves at shift $-d_j$ and $d_j$ leaves at shift $+P$. On any
integer interval $\{a, a + 1, \dots, a + P + d_j - 1\}$ of length
$P + d_j$, the map $z \mapsto a + ((z - a + P) \bmod (P + d_j))$ has
ordinary integer difference $+P$ on $d_j$ elements and $-d_j$ on $P$
elements, so placing each leaf at $z$ and paying its image fills the
interval bijectively with one integer per leaf.

Take $\lfloor Q_j/P\rfloor$ blocks for each $j$. They use at most
$\sum_j d_jQ_j/P<Q_+$ positive steps. Fewer than $P$ leaves remain
at each negative hub, hence boundedly many in total. While these
remaining negative shifts contain a nonempty subsequence summing
to $0$ modulo $P$, extract
a minimal such subsequence, say with integer sum $-a P$ ($a \ge 1$).
Walking through this subsequence and returning via $a$ steps of $+P$
forms a simple cycle. Indeed, the proper nonempty partial sums of
the negative steps decrease strictly and are nonzero modulo $P$ by
minimality. The returning steps visit increasing multiples of $P$.
Use successive sites around this cycle as leaf labels, each paying
the next site as its colour. Place all blocks in consecutive disjoint
intervals immediately to the left of the existing construction, and
then place the boundedly many cycles there in further disjoint
intervals of bounded length.

The remaining positive quota is
$Q_+^{\mathrm{rem}} = (D / P) m + o(m) > 0$, confirming that all
preceding leaves of $p$ were available. Starting at the current greatest
colour $c$, take all $Q_+^{\mathrm{rem}}$ remaining steps of size $P$
(costing $P$ integers per step), followed in any order by the boundedly
many remaining negative steps (which have bounded total magnitude and no
nonempty subsequence summing to $0$ modulo $P$). After leaving the
$P$-progression, this bounded negative tail stays strictly above $c$,
visits distinct integers (two equal vertices would give a zero-sum
subsequence), and never hits any progression vertex (every progression
vertex is congruent to $c$ modulo $P$).

Every block uses $1$ integer per leaf, the final $P$-progression uses
$P$ integers per leaf (an excess of $P - 1$ per step over the leaf
count), and every other part of the construction has span $O(u)=o(m)$.
The number of $B$-leaves away from $r$ is at most
$m-q_r=(1-\lambda_r)m+o(m)$. Thus the total span of all $B$-labels
and colours is at most
\[
  (1 - \lambda_r) m + \frac{P - 1}{P} D m + o(m) < m
\]
for all sufficiently large $m$, because $(P - 1) D / P < \lambda_r$
(for $h = 2$, the second term vanishes since $P = 1$). The $A$-labels
span $O(u) = o(m) < m$. Reducing modulo $m$ preserves injectivity on
each bipartition class and on colours, and every used $B$-label is
already a paid colour. Assigning all unused colours in $\Z_m$ verbatim
to the leaves of $r$ completes the proof of \cref{thm:hubs}. \qed

\begingroup
\setlength{\bibsep}{0pt}
\Needspace{22\baselineskip}

\endgroup

\end{document}